\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Inverse problems and unique recovery}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Inverse Problems and Unique Recovery in Structural Realizability},
  pdfkeywords={Rational points, inverse problems, extension degrees, unique recovery, canonical dimension}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\T}{\Omega_k}
\newcommand{\LL}{\mathcal L_k}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\Hull}{\mathcal H}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\pt}[1]{p_{#1}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Inverse Problems and Unique Recovery\\in Structural Realizability}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
For a finite-type scheme over a number field, consider the predicate recording which extensions admit a point. We prescribe its values on all Laurent series fields. We allow finitely many positive tests on algebraic extensions and arbitrary negative tests. We may also specify the degrees of all positive finite extensions. We characterize unique recovery in terms of the field factors of a finite \'etale scheme. When recovery fails and solutions exist, below each solution we construct a copy of any given finite distributive lattice in each intrinsic dimension \(n\ge c+1\), where \(c\) is the minimum dimension of a presentation of the proper hull. The copies form a product with a descending chain, and the threshold is sharp. For arbitrary field tests we determine the forced answers, the minimum presentation dimension and the effect of degree data on verification of a specified solution.
\end{abstract}



\section{Introduction}

Suppose we know, for some extensions \(K/k\), whether a system of polynomial equations over \(k\) has a solution in \(K\). When do these answers determine solvability over every extension? Even a complete list of the degrees of finite extensions admitting solutions can leave a choice of fields at a given degree. Two nonisomorphic quadratic extensions, for instance, give different embedding conditions with the same set of degrees. We quantify this ambiguity with a fixed geometric constraint.

For a finite-type \(k\)-scheme \(X\) write \(P_X(K)=1\) if \(X(K)\ne\varnothing\), and \(P_X(K)=0\) otherwise. The function \(P_X\) on all extensions of \(k\) is the \emph{structural realizability predicate} of \(X\), or simply its predicate. We identify equal functions and order them by implication, so \(Q<P\) means \(Q\le P\) and \(Q\ne P\). Disjoint union and product represent join and meet. We call \(X\) a presentation of \(P_X\). For \(P\ne0\) its \emph{intrinsic dimension} is
\[
 d(P)=\min_{P_X=P}\dim X.
\]
Throughout, \(k\) has characteristic zero. The rule \(\Hull(P)(K)=P(K((t)))\) defines the least predicate above \(P\) admitting a proper presentation. We call it the \emph{proper hull}. Prescribing the hull is equivalent to prescribing the answers on all large fields (Lemma~\ref{lem:hull}).

Fix a nonzero proper predicate \(H\), meaning one that admits a proper presentation. A solution \(P\) must have hull \(H\), be true on a list of positive tests, and be false on a list of negative tests. Each test specifies one extension of \(k\). When \(k\) is a number field, we may in addition prescribe the entire \emph{degree spectrum}
\[
 D(P)=\{[E:k]:[E:k]<\infty,\ P(E)=1\}\subseteq\N=\{1,2,\ldots\}.
\]
A profile consists of the prescribed data, and its fiber is the set of solutions. We call it feasible if this set is nonempty. Recovery always refers to the predicate. Many schemes can have the same predicate.

Write \(\pt E=P_{\Spec E}\) for a finite extension \(E/k\), so \(\pt E(K)=1\) means that \(E\) embeds into \(K\) over \(k\). If \(H\) has a finite \'etale presentation, write
\begin{equation}\label{eq:etale}
 H=\bigvee_{i=1}^s \pt{E_i},\qquad m_i=[E_i:k],
 \qquad E_i\not\hookrightarrow_k E_j\quad(i\ne j).
\end{equation}
Remove redundant factors to obtain this form. The fields are unique up to permutation and \(k\)-isomorphism by evaluation at each \(E_i\). A field is \emph{tested positively} if it occurs, up to \(k\)-isomorphism, on the positive list.

\begin{theorem}[Unique recovery and strict alternatives]\label{thm:main}
Let \(k\) be a number field. Fix a feasible profile with nonzero proper hull \(H\) and put \(c=d(H)\). The positive list consists of finitely many algebraic extensions of \(k\), possibly of infinite degree. The negative list may consist of arbitrary extensions, with no bound on its size.
\begin{enumerate}
\item Without a prescribed spectrum, recovery is unique precisely when \(H\) has form \eqref{eq:etale} and every \(E_i\) is tested positively.
\item With \(D(P)=S\) prescribed, recovery is unique precisely when \(H\) has form \eqref{eq:etale}, \(S=D(H)\), and \(E_i\) is tested positively for each \(i\) with
\[
                    m_j\mid m_i\quad\text{for some }j\ne i.
\]
\end{enumerate}
In either unique case the solution is \(H\).

Otherwise fix any solution \(P\). For every finite distributive lattice \(B\) there are solutions \(Q_{b,n}<P\), for \(b\in B\) and \(n\ge c+1\), such that
\begin{equation}\label{eq:grid}
 \begin{aligned}
 d(Q_{b,n})&=n,\\
 Q_{b,n}\le Q_{b',n'}&\ \Longleftrightarrow\
                b\le b'\ \text{and}\ n\ge n',\\
 Q_{b,n}\vee Q_{b',n'}&=Q_{b\vee b',\,\min(n,n')},\\
 Q_{b,n}\wedge Q_{b',n'}&=Q_{b\wedge b',\,\max(n,n')}.
 \end{aligned}
\end{equation}
There is an infinite family of pairwise nonisomorphic number fields of a single degree on which \(P\) is true and every \(Q_{b,n}\) is false. If \(d(P)>0\), one can require \(D(Q_{b,n})=D(P)\) throughout, even when no spectrum was prescribed.
\end{theorem}

Fixing \(b\) gives a chain \(P>Q_{b,c+1}>Q_{b,c+2}>\cdots\). Fixing \(n\) gives the whole lattice \(B\) in that dimension. The starting dimension \(c+1\) depends only on the hull, even if \(d(P)\) is much larger. The bound is sharp in every positive hull dimension (Proposition~\ref{prop:sharp}).

Example~\ref{ex:trans} shows why the positive tests are assumed algebraic.

\begin{example}\label{ex:fields}
Over \(\Q\) take \(H\) to be the join for a quadratic and a cubic field. Given \(D(P)=D(H)\), no field tests are needed. At degree two the quadratic field is the only possibility, and at degree three the cubic field is the only possibility. Replace the cubic by a quartic field containing no copy of the quadratic field. The quadratic field now accounts for every required degree, including four. Testing the quartic field positively is necessary and sufficient for uniqueness. This remains necessary with arbitrary compatible negative tests.
\end{example}

Under the hypotheses of Theorem~\ref{thm:main}, a nonsingleton fiber has no minimal element, but its dimensions have a minimum. This minimum is \(c\) or \(c+1\), and every larger integer occurs (Corollary~\ref{cor:range}). To decide between the two values we test whether points over the forbidden fields are dense on certain proper varieties (Theorem~\ref{thm:local}).

The proof starts with arbitrary lists. Sections~\ref{sec:types} and~\ref{sec:profile} give two bounds describing the possible predicates. In Section~\ref{sec:degree}, requiring a degree means allowing a choice of fields. Theorem~\ref{thm:mixed} computes the answers forced by these choices. Corollary~\ref{cor:saved} counts the tests still needed to verify a given target. The fiber can fail to be closed under meet (Example~\ref{ex:meet}), so the sublattices in \eqref{eq:grid} require a separate construction. Section~\ref{sec:strict} uses finite extensions to distinguish elements at each level and independent curve coordinates to distinguish the levels.

\paragraph{Relation to prior work.}
Priestley duality \cite{Priestley} and positive type spaces \cite[Proposition~2.3 and Lemma~2.4]{Haykazyan} supply the ordered-space framework. Verification by the two borders of a finite monotone family appears in Mannila and Toivonen \cite[Theorem~4]{MT}. Here we use the patch topology, in which both truth and falsity of a point condition are open. We allow prior bounds and existential choices of fields. For nonempty \(X\), \(d(P_X)\) equals the canonical dimension of \(X\) in the sense of the essential dimension of its class of point fields \cite[\S4]{Merkurjev}. This follows from \cite[Definition~6.7, Lemma~6.8 and Corollary~6.16]{DDF} with no free variables, using a disjoint union of reduced affine charts if necessary. Our minimum-dimension formula for labeled fields is a geometric specialization of the relative dimension theory of Daans, Dittmann and Fehm \cite{DDF}. We explain the specialization after Theorem~\ref{thm:rank}.

Over \(\Q\), the class of extensions satisfying \(P_X\) is also called the point spectrum of \(X\). Relative implication between such classes is studied in \cite{Li}. The degree spectrum here retains only the degrees of finite extensions in the class.

The degree argument uses the moving and closed-point results of Gabber, Liu and Lorenzini \cite{GLL}. The use of high-genus curves to separate existential theories occurs in Anscombe and Fehm \cite{AF}. Recognition of independent curve coordinates goes back to Miller and Schoutens \cite{MS} and uses product factorization as in \cite{MPSS}. In our construction, Hilbert irreducibility supplies fields of a common degree, and lowering the dimension of one solution with extra negative tests makes the threshold depend only on \(H\).

\section{Proper hulls and field types}\label{sec:types}

Throughout Sections~\ref{sec:types} and~\ref{sec:profile}, \(k\) has characteristic zero. All embeddings and morphisms respect \(k\) unless another base is indicated. Except where specified, a presentation need not be reduced or separated. For point predicates we may replace any finite-type scheme by a disjoint union of smooth integral affine strata of its reduction, using Noetherian induction. This preserves the dimension of a nonempty scheme. Each stratum \(V\) admits a smooth projective integral compactification \(W\) by resolution in characteristic zero \cite{Hir}.

\begin{lemma}\label{lem:hull}
For any such pair \(V\subseteq W\) and any extension \(K/k\),
\[
                  V(K((t)))\ne\varnothing\iff W(K)\ne\varnothing .
\]
A point on the left, when one exists, can be chosen over a subfield of \(K((t))\) finite over \(K(t)\). Consequently \(\Hull(P)\) is the least proper predicate majorizing \(P\), preserves both lattice operations, and satisfies \(d(\Hull(P))\le d(P)\) for \(P\ne0\). Two predicates have the same hull precisely when they agree on all large extensions of \(k\).
\end{lemma}
\begin{proof}
Properness gives specialization. Conversely take \(w\in W(K)\). If the dimension is zero, \(V=W\). Otherwise take \'etale coordinates near \(w\) on \(W_K\) centered at zero. The open \(V_K\) is dense, so a nonzero local function \(f\) at \(w\) vanishes on its complement near \(w\). In the completion \(K[[x_1,\ldots,x_r]]\), choose \(a\in K^r\) at which the lowest nonzero homogeneous part of \(f\) does not vanish. This is possible since \(K\) is infinite. The substitution \(x_i=a_it\) gives an arc whose generic point belongs to \(V_K\). Over the \(K(t)\)-point with coordinates \(a_it\) the \'etale chart has zero-dimensional fiber of finite type. Thus the point descends to a finite extension of \(K(t)\) inside \(K((t))\).

For a disjoint union of strata the hull is the join of their compactification predicates. Apply this to a presentation of least dimension. The formula for \(\Hull\) gives preservation of joins and meets, monotonicity and \(P\le\Hull(P)\). Proper predicates are fixed by the valuative criterion, which proves leastness. Recall that a field is large if every smooth geometrically integral curve with a rational point has infinitely many. By Pop's criterion a field is large exactly when it is existentially closed in its Laurent series field, and Laurent series fields themselves are large \cite[Proposition~1.1]{Pop}, \cite[\S1]{PP}. Point conditions are existential, which proves the last assertion.
\end{proof}

For smooth projective integral \(W\) and proper \(Y\), a rational map \(W\dashrightarrow Y\) gives \(P_W\le P_Y\). Indeed, use the lemma on the open of definition and specialize on \(Y\). Conversely the inequality gives a \(k(W)\)-point of \(Y\). We use this form of the Lang--Nishimura principle \cite{Poonen}.

\begin{lemma}[Representatives and tests for a hull]\label{lem:factors}
A nonzero proper predicate \(H\) admits a presentation
\[
 H=\bigvee_{i=1}^s P_{W_i},\qquad
 c_i=\dim W_i=d(P_{W_i}),\qquad c=d(H)=\max_i c_i,
\]
where the \(W_i\) are smooth projective integral and their predicates are pairwise incomparable. For this choice,
\begin{equation}\label{eq:hull}
 \Hull(P)=H\quad\Longleftrightarrow\quad
 P\le H\ \text{ and }\ P(k(W_i)((t)))=1\quad(1\le i\le s).
\end{equation}
\end{lemma}
\begin{proof}
Start with a presentation of \(H\) of dimension \(c\), take the compactifications from Lemma~\ref{lem:hull}, and discard redundant terms. For a single smooth projective integral \(W\), consider a presentation of \(P_W\) of dimension \(d(P_W)\). A point of this presentation over \(k(W)\) descends to the residue field \(M\subseteq k(W)\) of its image, with \(\trdeg_k M\le d(P_W)\). Since \(W(M)\ne\varnothing\), we obtain a rational self-map of \(W\) with image closure \(Z\) of dimension at most \(d(P_W)\). A smooth projective resolution of \(Z\) receives a dominant rational map from \(W\) and maps back to \(W\). Hence it has predicate \(P_W\) and dimension \(d(P_W)\). Replacing each term gives the claimed maximum by minimality of \(c\).

For \eqref{eq:hull}, the displayed tests mean that \(\Hull(P)\) holds over \(k(W_i)\). Since \(\Hull(P)\) is proper this says \(P_{W_i}\le\Hull(P)\) for every \(i\). The other inequality follows from \(P\le H\), and the converse is immediate.
\end{proof}

We write \(\LL\) for the bounded distributive lattice of predicates, with bounds \(0=P_\varnothing\) and \(1=\pt k\). With the product topology and coordinate order put
\[
 e_K=(P(K))_{P\in\LL},\quad
 \T=\{e_K:K/k\text{ a field extension}\}\subseteq\{0,1\}^{\LL},
 \quad [P]=\{e_K:P(K)=1\}.
\]
An upper set contains every type above each of its members. Write \(\up A,\dn A\) for upper and lower closure, and use a single point for a singleton. A bar denotes topological closure.

\begin{lemma}[Ordered separation]\label{lem:sep}
The space \(\T\) is compact Hausdorff with closed order. The closure of a family of field types consists of types of ultraproducts of fields from the family. Moreover \(e_F\le e_E\) exactly when \(F\) embeds over \(k\) in an ultrapower of \(E\). If \(L\) is closed upper and \(U\) open upper with \(L\subseteq U\), then
\[
                           L\subseteq[P]\subseteq U
\]
for some predicate \(P\). In particular the clopen upper sets are exactly the sets \([P]\).
\end{lemma}
\begin{proof}
In the language of rings with constants for \(k\), a point condition is an existential sentence by a finite affine cover. Conversely, write the quantifier-free part of an existential sentence in disjunctive normal form and replace \(f\ne0\) by \(fy=1\) with an extra variable. This produces a finite union of affine conditions.

At a point of the product closure choose a field from the family for each finite coordinate neighborhood, directed by refinement. An ultrafilter containing all tails gives the specified type by \L o\'s's theorem \cite{Marker}. Conversely every finite coordinate condition holding in such an ultraproduct holds in some factor. This proves the closure assertion and compactness. The order is an intersection of closed coordinate inequalities. For the embedding assertion, every finite fragment of the atomic and negated atomic diagram of \(F\) over \(k\) can be realized in \(E\) if \(e_F\le e_E\). Taking an ultrafilter on finite fragments containing all tails yields an embedding in an ultrapower. The reverse implication follows by existential preservation.

For \(x\in L\) and \(y\notin U\) we have \(x\not\le y\), so a coordinate is true at \(x\) and false at \(y\). Compactness of the complement of \(U\) gives a finite meet of these coordinates true at \(x\) and supported in \(U\). Compactness of \(L\) gives a finite join of the resulting neighborhoods covering \(L\). Empty joins and meets use the two bounds.
\end{proof}

\section{Arbitrary lists of fields}\label{sec:profile}

Let \(\cA,\cB\) be sets of extensions with prescribed values one and zero. For now the hull and these labels are the only data. The zero hull allows only \(P=0\), so we keep \(H\ne0\). We assume \(H(A)=1\) for every \(A\in\cA\), a necessary condition. With \(W_i\) as in Lemma~\ref{lem:factors}, put
\begin{align}
 K_i&=k(W_i),\qquad \lambda_i=e_{K_i((t))},\qquad
 A^*=\{e_A:A\in\cA\}\cup\{\lambda_1,\ldots,\lambda_s\},\nonumber\\
 B^*&=\{e_B:B\in\cB\},\qquad
 L=\up\overline{A^*},\qquad U=[H]\setminus\dn\overline{B^*}.
 \label{eq:LU}
\end{align}
Both closures use the full product topology. The upper and lower closures of compact sets are closed, by projection of the closed order relation. Hence \(L\) is closed upper and \(U\) open upper.

\begin{theorem}[Individual fields]\label{thm:interval}
The profile is feasible if and only if \(L\subseteq U\). Equivalently, no ultraproduct of the augmented positive fields embeds into an ultrapower of an ultraproduct of negative fields. In the feasible case the fiber is
\[
                 \{P\in\LL:L\subseteq[P]\subseteq U\}.
\]
The intersection of its truth sets is \(L\), and their union is \(U\). A least solution exists exactly when \(L\) is clopen, a greatest one exactly when \(U\) is clopen. Recovery is unique exactly when \(L=U\).
\end{theorem}
\begin{proof}
By \eqref{eq:hull} and clopenness, the required constraints are exactly the two bounds. Apply Lemma~\ref{lem:sep}, noting that \(\overline{A^*}\subseteq[H]\). For \(x\notin L\), replace \(U\) by \(U\setminus\dn x\) and separate again to exclude \(x\). For \(x\in U\), replace \(L\) by \(L\cup\up x\) to include \(x\). These operations give the intersection and union, hence the remaining conclusions.
\end{proof}

\begin{cor}[Additional tests for a known solution]\label{cor:tests}
Fix a solution \(P\) and write \(C=[P]\). Let \(T_+,T_-\) be the types of additional fields on which \(P\) gives positive and negative answers. The answers isolate \(P\) if and only if
\[
       \min C\setminus L\ \subseteq\ \overline{T_+},
       \qquad
       \max(\T\setminus C)\cap U\ \subseteq\ \overline{T_-}.
\]
Here \(\min\) and \(\max\) denote sets of minimal and maximal elements. A finite verification exists precisely when both sets on the left are finite. Their combined cardinality is then the minimum number of tests if all extensions may be used.
\end{cor}
\begin{proof}
The new bounds are \(L\cup\up\overline{T_+}\) and \(U\setminus\dn\overline{T_-}\). Each point in \(C\) lies above some minimal member of \(C\). Indeed, in its compact lower section every descending chain has a lower bound by the finite intersection property, so Zorn's lemma applies. Dually the complement is generated downwards by its maximal points. As \(\overline{T_+}\subseteq C\) and \(\overline{T_-}\subseteq\T\setminus C\), a missing extremal point can only be supplied by that point itself in the corresponding closure. Apply Theorem~\ref{thm:interval} and use that finite sets are closed and all types have field representatives.
\end{proof}

This counts tests for a specified target. It gives no uniform procedure for finding a target from unknown answers.

\subsection{Dimension of a separator}

For a finitely generated extension \(M/k\) take a smooth integral affine model \(V\) of function field \(M\). For any \(k\)-variety \(Y\), let \(Z_{\cB}(Y)\) be the Zariski closure in \(Y\) of the images of all \(B\)-points for \(B\in\cB\). We have
\begin{equation}\label{eq:dense}
 Z_{\cB}(V)=V
 \quad\Longleftrightarrow\quad
 M\hookrightarrow_k \text{ an ultraproduct of fields from }\cB
 \quad\Longleftrightarrow\quad e_M\in\dn\overline{B^*}.
\end{equation}
Indeed, density provides a point avoiding the zeros of any finite list of nonzero elements of \(k[V]\). Taking an ultraproduct over such lists with all tails in the ultrafilter embeds \(k[V]\), hence \(M\). This implies the order condition. Conversely every nonempty principal open has an \(M\)-point, so the order condition puts a point on it over some negative field. This proves independence of the model.

For \(x=e_E\) set
\[
 r(x)=\min\{\trdeg_k M:k\subseteq M\subseteq E,\ M/k\text{ finitely generated},
             \ H(M)=1,\ e_M\notin\dn\overline{B^*}\},
\]
with empty minimum \(+\infty\).

\begin{theorem}[Least dimension]\label{thm:rank}
The number \(r(x)\) depends only on the type \(x\). With value \(+\infty\) assigned to an empty fiber, its least dimension is
\begin{equation}\label{eq:rank}
              d_{\min}=\max_{x\in\overline{A^*}}r(x).
\end{equation}
Whenever finite, this minimum is attained by a smooth affine scheme.
\end{theorem}
\begin{proof}
For \(j\ge0\) take the union \(G_j\) of all \([P_V]\) with \(V\) smooth integral affine of dimension at most \(j\) and \([P_V]\subseteq U\). A point of \(V\) over \(E\) gives a residue subfield \(M\subseteq E\) of transcendence degree at most \(j\) with \(e_M\in U\). Conversely, for such an \(M\), shrink a smooth affine model to avoid \(Z_{\cB}\) using \eqref{eq:dense}, and shrink again so that the \(M\)-point of a presentation of \(H\) extends to a morphism. Taking a nonempty affine open gives the required \(V\). Thus
\[
           G_j=\{x:r(x)\le j\},\qquad \bigcup_{j\ge0}G_j=U.
\]
For the second equality separate \(\up x\) inside \(U\) for each \(x\in U\) and stratify a presentation of the separator.

A solution of dimension \(j\) covers \(\overline{A^*}\) by the truth sets of its strata in \(G_j\). Conversely, if \(\overline{A^*}\subseteq G_j\), a finite subcover by the defining opens gives a solution by disjoint union. A finite disjoint union of affine schemes is affine. In the feasible case compactness bounds the ranks, and the nonempty set of ranks has a maximum. Otherwise some \(x\in\overline{A^*}\) lies outside \(U\).
\end{proof}

For comparison with \cite[Definition~4.1, Lemma~6.14 and Proposition~6.15]{DDF}, assume feasibility and let \(\varphi\) describe any solution. Let \(\Sigma\) be the common first-order theory of the augmented positive fields, the negative fields and all fields on which \(H\) fails. An existential sentence is equivalent to \(\varphi\) modulo this theory precisely when it describes a solution, by \eqref{eq:hull}. In particular \(d_{\min}\) equals the relative essential fibre dimension \(\operatorname{efd}_{\Sigma}(\varphi)\). Indeed the residue fields of points of a minimum-dimensional solution give the bound \(\operatorname{efd}_{\Sigma}(\varphi)\le d_{\min}\). Conversely, base change to \(k\) in \cite[Lemma~6.14]{DDF} gives an affine solution of dimension at most \(\operatorname{efd}_{\Sigma}(\varphi)\). The description in \eqref{eq:dense} makes the obstruction explicit on models of subfields and also treats infeasibility.

\subsection{The exact cost of the hull}

\begin{theorem}[Dimension contributed by each factor]\label{thm:local}
For a feasible profile as in \eqref{eq:LU}, set \(\epsilon_i=1\) if \(Z_{\cB}(W_i)=W_i\), and \(\epsilon_i=0\) otherwise. Then
\[
 r(\lambda_i)=c_i+\epsilon_i,\qquad
 d_{\min}=\max\left\{\sup_{x\in\overline{\{e_A:A\in\cA\}}}r(x),
                                  \ \max_i(c_i+\epsilon_i)\right\},
\]
where the empty supremum is taken as zero. In particular, for finitely many positive fields of transcendence degree at most \(c=d(H)\), with arbitrary negative fields, \(d_{\min}=c\) if every \(W_i\) of dimension \(c\) has \(Z_{\cB}(W_i)\ne W_i\), and \(d_{\min}=c+1\) otherwise.
\end{theorem}
\begin{proof}
A nonempty affine open of \(W_i\) avoiding \(Z_{\cB}(W_i)\), when available, witnesses \(r(\lambda_i)\le c_i\). In all cases choose a smooth stratum \(V\) of a solution with a \(K_i((t))\)-point. By Lemma~\ref{lem:hull} it has a point over a subfield finite over \(K_i(t)\) inside \(K_i((t))\). This proves \(r(\lambda_i)\le c_i+1\).

Conversely take any smooth integral affine witness \(V\) for \(\lambda_i\) as in the proof of Theorem~\ref{thm:rank}, with compactification \(Y\). Then
\[
             P_{W_i}\le P_Y\le H .
\]
Indeed \(Y(K_i)\ne\varnothing\) by specialization and \(P_V\le H\). Evaluating \(H\) at \(k(Y)\) gives \(P_Y\le P_{W_j}\) for some \(j\). Incomparability forces \(j=i\) and \(P_Y=P_{W_i}\). The image closure \(Z\) of a rational map \(W_i\dashrightarrow Y\) has \(P_{W_i}\le P_Z\le P_Y\) by properness, so \(\dim V\ge\dim Z\ge c_i\). If \(\dim V=c_i\), the map is dominant. A nonempty open of \(W_i\) then maps into \(V\) and has no points over the negative fields. This proves the rank formula.

Apply \eqref{eq:rank}. Each individual positive field \(A\) has \(r(e_A)\le\trdeg_k A\) by taking the residue field of a point on a solution. A finite positive list contributes no new limit points.
\end{proof}

The density condition is independent of the minimal models. Evaluating two incomparable decompositions at their generic fields matches the factor predicates up to permutation. Two minimal smooth projective representatives of the same factor admit rational maps both ways, and each map is dominant by the image argument above. A dominant rational map carries a dense family of point images on its domain of definition to a dense family on the target.

\section{Prescribing the complete degree spectrum}\label{sec:degree}

From now on \(k\) is a number field. For general \(P\), \(D(P)\) is upward closed under divisibility because a number field has extensions of every positive degree, for instance by Eisenstein's criterion. In particular \(D(\pt E)=[E:k]\N\).

\begin{lemma}[Specialization avoiding finitely many fields]\label{lem:hilbert}
Let \(K/k\) be a finite extension. Suppose a geometrically integral \(K\)-variety \(V\) admits a dominant generically finite rational map to \(\A^s_K\) of degree \(a>1\), where \(s\ge1\). Given finitely many finite extensions of \(k\) none of which embeds into \(K\), there are infinitely many pairwise nonisomorphic extensions \(F/k\) containing \(K\) such that
\[
 [F:K]=a,\qquad V(F)\ne\varnothing,\qquad
 \text{none of the listed fields embeds into }F .
\]
\end{lemma}
\begin{proof}
Inside an algebraic closure take a finite Galois extension \(M/k\) containing \(K\), the listed fields and any previously chosen fields. Restrict the rational map to a finite \'etale cover over a nonempty open of \(\A^s_K\). Base change the source to \(M\) and regard it as a cover of the same open over \(K\) by composing with the projection. It is integral by geometric integrality. By Hilbert irreducibility over \(K\) \cite{Serre} it has an integral fiber over a \(K\)-point. The original fiber is therefore \(\Spec F\) with \([F:K]=a\), and \(F\otimes_K M\) is a field. Thus \(F\cap M=K\). Every \(k\)-conjugate of a listed field lies in \(M\), so none can lie in \(F\). Since \([F:K]>1\), \(F\) is also not \(k\)-isomorphic to any previously chosen field. Iterate.
\end{proof}

\begin{lemma}[Degrees and their witnesses]\label{lem:tail}
For every \(P\), the set \(D(\Hull(P))\setminus D(P)\) is finite. For every sufficiently large \(n\in D(P)\), infinitely many pairwise nonisomorphic degree-\(n\) extensions of \(k\) satisfy \(P\).
\end{lemma}
\begin{proof}
It suffices to work with one smooth integral affine stratum \(V\) and its smooth projective compactification \(W\), and take a finite union. In dimension zero \(V=W=\Spec K\). For any \(a>1\), apply Lemma~\ref{lem:hilbert} to \(t\mapsto t^a\) on \(\A^1_K\) to get infinitely many witnesses of degree \(a[K:k]\).

In positive dimension \(V\) and \(W\) have the same index \(\delta\), the gcd of their closed point degrees, by \cite[Proposition~6.8]{GLL}. Every degree in \(D(P_W)\) is divisible by \(\delta\), since the residue field of the image of a point over a finite extension embeds into that extension. Every sufficiently large multiple of \(\delta\) occurs as a closed point degree on \(V\) by \cite[Proposition~7.5]{GLL}. The base is Hilbertian and \(V\) is regular, integral and generically smooth.

We recall the curve reduction in the proof of that proposition to distinguish the residue fields. Let \(K\) be the relative algebraic closure of \(k\) in \(k(V)\). By normality \(V\) is a \(K\)-variety, geometrically integral over \(K\), of index \(\delta/[K:k]\) over \(K\). The cited proof takes finitely many closed points realizing this gcd and a geometrically integral curve through them, smooth at those points. Its smooth projective model \(C\) has the same index and a nonempty open mapping to \(V\). Indeed the points lie on the open and the index is invariant on removing finitely many points from \(C\).

For every sufficiently large multiple \(a\) of this index, \(C\) has a map of degree \(a\) to \(\PP^1_K\). To see this, divide the chosen degrees by their gcd. They generate a cofinite additive submonoid of \(\mathbb N\cup\{0\}\), so \(a\) is the degree of an effective divisor supported on the chosen points. Riemann--Roch allows a function with exactly this polar divisor, since reducing any nonzero coefficient by one cuts out a proper subspace and \(K\) is infinite. Lemma~\ref{lem:hilbert} on the open of \(C\) now gives infinitely many distinct fields of degree \(a[K:k]\) over \(k\).
\end{proof}

Given \(S\subseteq\N\), write \(S_0\) for the elements of \(S\) minimal under divisibility. Every \(n\in S\) is divisible by some \(m\in S_0\). Enlarge the negative list to
\[
 \cB_S=\cB\cup\{E/k:[E:k]<\infty,\ [E:k]\notin S\},
\]
using representatives up to isomorphism. Recompute \(U\) in \eqref{eq:LU} with \(\cB_S\), denoting it by \(U_S\). The lower bound \(L\) is unchanged. Define
\[
                      T_m=\{e_E:[E:k]=m,\ e_E\in U_S\}\quad(m\in S_0).
\]
The degree refers to a chosen representative. For example \(e_k=e_{k(t)}\), since a point over \(k(t)\) specializes on a nonempty open of \(\A^1_k\) and \(k\) is infinite. For a finite extension \(E\), the principal upper set \(\up e_E=[\pt E]\) is clopen. Indeed an embedding preserves every predicate, and \(\pt E\) itself is true at \(e_E\). Thus \(e_E\in U_S\) means \(H(E)=1\) and \(E\) embeds in no field from \(\cB_S\).

\begin{theorem}[Individual fields and degrees]\label{thm:mixed}
Assume \(H\) is positive on \(\cA\). A solution with \(D(P)=S\) exists precisely when
\begin{equation}\label{eq:possible}
 L\subseteq U_S,\qquad T_m\ne\varnothing\quad(m\in S_0).
\end{equation}
These conditions imply that \(S\) is upward closed under divisibility, is contained in \(D(H)\), and omits only finitely many members of \(D(H)\).

When feasible, the minimum dimension is that in Theorems~\ref{thm:rank} and~\ref{thm:local} with \(\cB_S\) in place of \(\cB\). The union of the truth sets of all solutions is \(U_S\), and their intersection is
\begin{equation}\label{eq:forced}
             L_S=L\ \cup\!
                \bigcup_{m\in S_0}\ \bigcap_{x\in T_m}\up x .
\end{equation}
Recovery is unique exactly when \(L_S=U_S\). A greatest solution exists exactly when \(U_S\) is clopen. A least solution exists exactly when \(L_S\) is clopen and, for each \(m\in S_0\), either \(L\cap T_m\ne\varnothing\) or \(|T_m|=1\).
\end{theorem}
\begin{proof}
Necessity of \eqref{eq:possible} is immediate. Conversely, for \(e_E\in T_m\), all finite extensions of \(E\) have type in \(U_S\), so \(m\N\subseteq S\cap D(H)\). Since every member of \(S\) is a multiple of some \(m\in S_0\), this proves divisibility closure and \(S\subseteq D(H)\). By Theorem~\ref{thm:interval} choose \(R\) with \(L\subseteq[R]\subseteq U_S\). Then \(\Hull(R)=H\) and \(D(R)\subseteq S\). Lemma~\ref{lem:tail} shows that \(D(H)\setminus D(R)\) is finite. For each missing minimal degree choose \(e_{E_m}\in T_m\) and put
\begin{equation}\label{eq:repair}
                 P=R\vee\bigvee_{m\in S_0\setminus D(R)}\pt{E_m}.
\end{equation}
Every added term is supported in \(U_S\). All of \(S\) is covered by divisibility, proving sufficiency. These additions have dimension zero, so starting with an optimal \(R\) proves the dimension assertion.

For \(y\in U_S\) start with an \(R\) containing \(y\) to prove the union assertion. Every solution meets every \(T_m\), so it contains the right side of \eqref{eq:forced}. If \(y\) lies outside that side, \(L\subseteq U_S\setminus\dn y\) and each \(T_m\) contains an \(x\) with \(x\not\le y\). Separate inside the smaller open upper set and use \eqref{eq:repair} with these choices. The resulting solution excludes \(y\).

The intersection is a solution exactly when it is clopen and meets every \(T_m\). If \(e_E\in T_m\cap L_S\) lies outside \(L\), there is a \(j\in S_0\) with \(T_j\subseteq\dn e_E\). Every degree-\(j\) representative of a type in \(T_j\) then embeds into \(E\). Thus \(j\mid m\), whence \(j=m\) by minimality, and same-degree embeddings are isomorphisms. This forces \(T_m=\{e_E\}\). Conversely a singleton \(T_m\) meets \(L_S\) by \eqref{eq:forced}. The other extremal criteria follow directly from the union and intersection.
\end{proof}

Once \(S\subseteq D(H)\) is known and such an \(R\) is available, only finitely many minimal degrees in \eqref{eq:repair} remain to be checked. The inclusion matters. With no field tests, take \(R=H=\pt E\) for a quadratic \(E/k\) and \(S=\N\setminus\{1\}\). Then \(L\subseteq[R]\subseteq U_S\), yet \(S_0\setminus D(R)\) contains all odd primes.

\Needspace{10\baselineskip}
\begin{cor}[Tests saved by the spectrum]\label{cor:saved}
For a solution \(P\) with \(D(P)=S\), let \(C=[P]\) and put
\[
 J(C)=\{x:\ \{e_E:[E:k]=n,\ e_E\in C\}=\{x\}
                         \text{ for some }n\in S_0\}.
\]
This set is finite. Additional tests of types \(T_+,T_-\) as in Corollary~\ref{cor:tests} isolate \(P\) with its spectrum exactly when
\[
       \min C\setminus (L\cup J(C))\ \subseteq\ \overline{T_+},
       \qquad
       \max(\T\setminus C)\cap U_S\ \subseteq\ \overline{T_-}.
\]
Again, a finite verification using arbitrary extensions exists exactly when both left sides are finite, and their combined cardinality is then optimal.
\end{cor}
\begin{proof}
By Lemma~\ref{lem:tail}, only finitely many degrees can have a unique positive field up to isomorphism. Furthermore no proper multiple of a positive degree can have a unique witness, by applying Lemma~\ref{lem:hilbert} to the power map over a smaller positive field.

By Theorem~\ref{thm:mixed} the union after testing equals \(U_S\setminus\dn\overline{T_-}\). As in Corollary~\ref{cor:tests}, this equals \(C\) precisely under the negative condition. Assume it holds. In \eqref{eq:forced} the new candidates of degree \(n\) are now exactly the types in \(C\) represented by fields of that degree. For \(x\in\min C\), all such candidates lie below \(x\) if and only if the candidate set is \(\{x\}\), since it is nonempty and lies in \(C\). Thus the spectrum forces exactly the minimal points in \(J(C)\) through the second term of \eqref{eq:forced}. The first term becomes \(L\cup\up\overline{T_+}\). This proves the positive condition and the count follows as before.
\end{proof}

For finite extensions \(E,E'\), equality \(e_E=e_{E'}\) implies mutual embeddings and hence isomorphism. Thus membership of a minimal type in \(J(C)\) means that a required degree has a unique positive field up to \(k\)-isomorphism. This is the mechanism in Example~\ref{ex:fields}.

\subsection{Finite tests on number fields}

\begin{lemma}\label{lem:open}
For each \(b\ge1\) there is a smooth geometrically integral open curve \(V_b/k\) with \(\Hull(P_{V_b})=1\) and \(D(P_{V_b})\cap\{1,\ldots,b\}=\varnothing\).
\end{lemma}
\begin{proof}
Take the smooth plane curve \(X^a+Y^a=Z^a\) with \(a\ge\max(7,b+2)\). It has a \(k\)-point. Its closed points of degree at most \(b\) are finite in number by Debarre and Klassen \cite[Theorem~1]{DK}. Delete them and apply Lemma~\ref{lem:hull}.
\end{proof}

\begin{prop}[Feasibility for finite lists]\label{prop:finite}
Suppose \(\cA,\cB\) are finite lists of finite extensions of \(k\). Without a spectrum, feasibility is equivalent to \(H(A)=1\) for each \(A\in\cA\) and the absence of an embedding of any \(A\in\cA\) into any \(B\in\cB\). With \(D(P)=S\) add the following requirements.
\begin{enumerate}
\item \(S\) is upward closed under divisibility, \(S\subseteq D(H)\), \(D(H)\setminus S\) is finite and \([A:k]\in S\) for every \(A\in\cA\).
\item For each \(n\in S_0\) dividing some \([B:k]\) with \(B\in\cB\), some degree-\(n\) field \(E\) with \(H(E)=1\) embeds in none of the fields in \(\cB\). For \(\cB=\varnothing\) this condition is vacuous.
\end{enumerate}
\end{prop}
\begin{proof}
Necessity follows by testing a solution. For sufficiency choose \(b\ge1\) at least all negative degrees and, if applicable, all degrees in \(D(H)\setminus S\). Use \(V_b\) from Lemma~\ref{lem:open}. Then
\[
           R=(H\wedge P_{V_b})\vee\bigvee_{A\in\cA}\pt A
\]
has hull \(H\) and realizes the lists. When degrees are prescribed, \(D(R)\subseteq S\). Use \eqref{eq:repair} with the fields supplied by \textup{(ii)} when the degree divides a negative degree. Otherwise any \(H\)-positive field of the required degree works by the tower law. Its multiples belong to \(S\).
\end{proof}

Proposition~\ref{prop:finite} gives an existence criterion. It does not decide rational points on the chosen proper varieties.

\begin{example}[Failure of closure under meet]\label{ex:meet}
Take \(H=1\), no field labels and \(S=\N\setminus\{1\}\). Start with \(P_{V_2}\) and adjoin one field predicate for each missing degree at least three, a finite list by Lemma~\ref{lem:tail}. Call this \(R\). For nonisomorphic quadratic fields \(E,E'\), both \(R\vee\pt E\) and \(R\vee\pt{E'}\) solve the profile. Their meet is false on every quadratic field. A common lower solution would have to realize degree two, so there is no least solution.
\end{example}

\subsection{Why both closures are needed}\label{sec:closures}

We give two profiles with \(k=\Q\) and the same
\[
 W:\ X^2+Y^2+Z^2=0\ \subseteq\PP^2,\qquad H=P_W,\qquad S=2\N .
\]
An odd-degree number field has a real embedding, and \(W\) has no real point. The field \(\Q(\sqrt{-1})\) splits \(W\), so \(D(H)=2\N\). There are infinitely many distinct quadratic splitting fields. For instance take \(\Q(\sqrt{-p})\) for primes \(p\equiv1\bmod 4\), using the sum of two squares theorem. In Examples~\ref{ex:neg} and~\ref{ex:pos} every number field is labeled, and all finite fragments are feasible with the same \(H,S\). The full profiles fail even without prescribing \(S\). In both cases the forbidden odd degrees already have negative labels.

\begin{example}[The negative closure]\label{ex:neg}
Fix a quadratic splitting field \(E_0\). Label a number field positive if and only if it contains a copy of \(E_0\). For any negative \(J\) take \(b\ge[J:\Q]\). Then
\[
             \pt{E_0}\vee (H\wedge P_{V_b})
\]
contains all augmented positives, hence their closure, and excludes \(J\). Choosing \(b\) for finitely many negatives proves finite feasibility, including the spectrum. Thus omitting the negative closure in \eqref{eq:LU} would permit these data.

Suppose a solution exists. A smooth integral affine stratum \(V\) of a presentation has a compactification \(Y\) with a point over \(\Q(W)\), by \eqref{eq:hull} and Lemma~\ref{lem:hull}. The constant field of \(\Q(Y)\) embeds into \(\Q(W)\), since algebraic constants are regular on normal \(Y\). It is therefore \(\Q\), so \(V\) is geometrically integral. If \(\dim V=0\) we already have a rational point. Otherwise take a Noether normalization of \(V\), composing with a squaring map on one coordinate if the degree is one. Lemma~\ref{lem:hilbert} with \(K=k=\Q\) gives a point over a field containing no copy of \(E_0\), a contradiction.

\end{example}

\begin{example}[The positive closure]\label{ex:pos}
Choose pairwise nonisomorphic quadratic splitting fields \(E_0,E_1,\ldots\). List all predicates over \(\Q\) as \(P_1,P_2,\ldots\), possible by the finite description of affine equations. Select \(E_0\), and for \(i\ge1\) select \(E_i\) exactly when \(P_i(E_i)=0\). Put \(R=H\wedge P_{V_2}\). Label a number field positive if \(R\) holds there or it contains a selected field, and negative otherwise.

Each original positive type belongs to \([R]\) or to the truth set of a single selected field predicate. Each such clopen upper set excludes the whole negative closure, and \([R]\) contains all the Laurent tests. Omitting the positive closure would therefore permit this profile. For any finite fragment, adjoin to \(R\) the predicate \(\pt{E_0}\) and finitely many selected field predicates witnessing the remaining positives. This preserves \(S\). On the full list the label at \(E_i\) is \(1-P_i(E_i)\) for \(i\ge1\), since \(R\) fails on quadratic fields. No predicate realizes all labels.
\end{example}

\section{Strict alternatives below a solution}\label{sec:strict}

We prove Theorem~\ref{thm:main}. The positive tests are finitely many algebraic extensions. The negative tests are unrestricted because every predicate below a solution satisfies all its negative tests. We first produce a solution that loses infinitely many positive number fields of a fixed degree. We then use some of those fields to distinguish predicates of the same dimension and products of curves to control the dimension itself.

\subsection{A common lower solution}

If \(H\) has form \eqref{eq:etale}, positivity at \(E_i\) forces \(\pt{E_i}\le P\). Thus testing every factor positively forces \(P=H\). Suppose \(D(P)=D(H)\) and no \(m_j\) with \(j\ne i\) divides \(m_i\). Some field of degree \(m_i\) satisfies \(P\). It contains a factor \(E_j\) by \(P\le H\), so \(j=i\), and it must be isomorphic to \(E_i\). This proves sufficiency in both uniqueness statements.

Assume the relevant uniqueness condition fails, and let \(P\) be any solution. As before \(c=d(H)\).

\begin{lemma}\label{lem:detect}
One can choose a solution \(R\le P\) of dimension at most \(c+1\) and an integer \(h\ge1\) such that infinitely many pairwise nonisomorphic degree-\(h\) fields \(F/k\) satisfy
\begin{equation}\label{eq:loss}
                     P(F)=1,\qquad R(F)=0 .
\end{equation}
If \(d(P)>0\) or a spectrum is prescribed, we may require \(D(R)=D(P)\). Moreover the construction gives \(R\le R_0\), where
\begin{equation}\label{eq:base}
             R_0=(P\wedge P_{V_h})\vee\bigvee_{E\in\mathcal E}\pt E
\end{equation}
for \(V_h\) as in Lemma~\ref{lem:open} and a finite list \(\mathcal E\) none of whose members embeds into any of these \(F\). We take \(V_h\) with smooth completion of genus greater than two.
\end{lemma}
\begin{proof}
We choose a finite extension \(K/k\), a positive-dimensional geometrically integral affine \(K\)-variety \(V\) with \(V(L)\ne\varnothing\) implying \(P(L)=1\) for \(L/K\), and a list \(\mathcal E\) of \(P\)-positive finite extensions of \(k\). None may embed into \(K\), and each positive test must contain one of them.

\emph{Case \(d(P)>0\).} Stratify a presentation of \(P\) into smooth integral affine strata. The algebraic constants in each function field form a finite extension of \(k\) and are regular on the stratum by normality. If all these extensions were positive, their field predicates would present \(P\) in dimension zero. Indeed any point on a stratum supplies its constants, and every extension of a positive field is positive. Thus some stratum \(V\) has constant field \(K\) with \(P(K)=0\). It has positive dimension and is geometrically integral over \(K\) by regularity of \(K(V)/K\). For each positive test \(A\), a point over \(A\) is defined over a finite subextension because \(A/k\) is algebraic. Include one such field in \(\mathcal E\). No \(P\)-positive finite extension embeds into \(K\).

\emph{Case \(d(P)=0\).} Reduction in characteristic zero gives a finite \'etale presentation. Hence \(P=H\), and any prescribed spectrum is \(D(H)\). In \eqref{eq:etale} choose an untested factor \(K=E_i\), with \(m_j\mid m_i\) for some \(j\ne i\) if the spectrum is prescribed. Take \(V=\A^1_K\). Include all other factors in \(\mathcal E\). When a spectrum is prescribed they already cover \(D(H)\), since \(m_i\N\subseteq m_j\N\). Include also each finite positive test. If such a test embedded into \(K\), a factor contained in the test would embed into \(E_i\). Incomparability would force the test to be isomorphic to \(E_i\). For each infinite algebraic positive test, take a finite subextension containing a factor and of degree greater than \([K:k]\). These choices meet both requirements.

\emph{Specialization.} Take a finite dominant map \(V\to\A^s_K\) of degree \(a>1\) by Noether normalization, composing with a squaring map on the first coordinate if necessary. Set \(h=a[K:k]\). Use the open Fermat curve \(V_h\) from Lemma~\ref{lem:open}. Its completion has degree at least seven and hence genus greater than two. If \(d(P)>0\), add to \(\mathcal E\) one \(P\)-positive field of each degree in
\[
                         D(P)\setminus D(P\wedge P_{V_h}).
\]
This set is finite by Lemma~\ref{lem:tail}, since both predicates have hull \(H\). The new fields still cannot embed into \(K\). Now \(R_0\) in \eqref{eq:base} is a solution below \(P\) with the stated spectrum property. Lemma~\ref{lem:hilbert} gives infinitely many degree-\(h\) fields \(F\) on which \(P\) holds and into which no member of \(\mathcal E\) embeds. Since \(V_h(F)=\varnothing\), all these fields fail \(R_0\).

\emph{Dimension reduction.} Add as negative tests one representative of each type outside \([R_0]\) and require the spectrum \(D(R_0)\). The enlarged profile is feasible, witnessed by \(R_0\). Its positive list is still finite and algebraic. Theorems~\ref{thm:local} and~\ref{thm:mixed} give a solution \(R\) of dimension at most \(c+1\). The extra negatives say exactly that \(R\le R_0\). This proves \eqref{eq:loss} and retains the required spectrum.
\end{proof}

\subsection{Independent curve coordinates}

Fix \(F\) in the infinite family of Lemma~\ref{lem:detect}. Choose pairwise geometrically nonisomorphic smooth projective geometrically integral curves \(C_1,C_2,\ldots\) of genus two over \(k\). For example, take hyperelliptic double covers with six distinct \(k\)-rational branch points on \(\PP^1\), fixing five including \(0,1,\infty\) and varying the sixth. Isomorphisms induce projective equivalences of the branch sets by uniqueness of the hyperelliptic pencil. Only finitely many choices are equivalent to a given set, since the inverse images of \(0,1,\infty\) determine the projectivity.

Let \(U_j\) be \(C_j\) with the images of all its \(F\)-points deleted. These are finitely many closed points by Faltings's theorem \cite{Faltings}. The idea of excluding constants by curves is related to \cite[Propositions~6.10 and 6.17(3)]{AF}. For a finite \(D\subseteq\N\) put
\[
        T_D=\prod_{j\in D}C_j,\qquad K_D=k(T_D\times_k\Spec F),
\]
where \(K_D\) denotes the function field of the base change of \(T_D\) to \(F\), with \(K_\varnothing=F\).

\begin{lemma}\label{lem:coordinates}
The algebraic constants in \(K_D\) over \(k\) form \(F\), and \(R(K_D)=0\). Moreover \(U_j(K_D)\ne\varnothing\) exactly when \(j\in D\). Each such point, together with \(F\), generates the coordinate field \(F(C_j)\) in \(K_D\).
\end{lemma}
\begin{proof}
Geometric integrality gives the constant field. A \(K_D\)-point of a curve defined over \(k\) gives a rational map over \(F\) from \((T_D)_F\). For target genus greater than one, each nonconstant map factors through one factor by \cite[Lemma~A.3]{MPSS}. Riemann--Hurwitz excludes a nonconstant map from a genus-two curve to the completion of \(V_h\). There is no constant point in \(V_h(F)\). The finite extensions in \(\mathcal E\) from \eqref{eq:base} cannot embed into \(K_D\), since they do not embed into \(F\). Thus \(R\le R_0\) gives \(R(K_D)=0\).

For target \(U_j\), all constant points have been deleted. A nonconstant map between the projective genus-two curves is an isomorphism by Riemann--Hurwitz. Only the \(j\)-th factor can work, and its projection does give a point. Every such map is that projection followed by an \(F\)-automorphism. This proves the coordinate assertion, as in \cite[Proposition~2.9 and Theorem~2.11]{MS}.
\end{proof}

\subsection{Controlling order and dimension at the same time}

For a nonempty finite \(D\subseteq\N\) let
\[
        Z_D=\pt F\wedge\bigwedge_{j\in D}P_{U_j}.
\]
We have \(Z_D\le P\) because \(P(F)=1\). The separate condition \(\pt F\) has dimension zero. This allows the number of curve factors alone to determine the dimension of the added term.

Let \(\mathcal U\) be the lattice of nonempty finitely generated upper sets of the poset of finite subsets of \(\N\), ordered by inclusion. Each \(A\in\mathcal U\) has a unique finite antichain of minimal generators \(\min A\). The intersection of two such upper sets is generated by the pairwise unions of their generators. Put
\[
 D_I=\{1,\ldots,c+1\}\cup\{c+1+i:i\in I\},\quad
 Z(A)=\bigvee_{I\in\min A} Z_{D_I},\quad
 Z_* = Z_{\{1,\ldots,c+1\}} .
\]
Thus \(Z(A)\le Z_*\), and \(Z\) preserves unions and intersections, since
\(Z_{D_I}\wedge Z_{D_J}=Z_{D_{I\cup J}}\) and redundant generators may be omitted.

\begin{prop}[Product of lattices]\label{prop:lattice}
For each integer \(r\ge1\), the lattice \(\mathcal U\times 2^{\{1,\ldots,r\}}\) embeds into \(\LL\) by a map preserving binary meets and joins. All its images are solutions strictly below \(P\). The element \(Q(A,J)\) corresponding to \((A,J)\) has
\begin{equation}\label{eq:dimension}
                   d(Q(A,J))=c+1+\max_{I\in\min A}|I| .
\end{equation}
\end{prop}
\begin{proof}
Choose \(r\) further fields \(F_1,\ldots,F_r\) from Lemma~\ref{lem:detect}, distinct up to \(k\)-isomorphism from one another and \(F\). Write \(p_i=\pt{F_i}\). The common term
\begin{equation}\label{eq:common}
 B_0=R\ \vee\!\bigvee_{1\le i<j\le r}(p_i\wedge p_j)
               \ \vee\!\bigvee_{i=1}^r(p_i\wedge Z_*)
\end{equation}
includes every pairwise overlap between different field conditions and every overlap between a field condition and the curve terms. Define
\[
                    Q(A,J)=B_0\vee Z(A)\vee\bigvee_{i\in J}p_i .
\]
All terms lie below \(P\), and \(R\le Q(A,J)\). Thus the labels and hull are preserved, and so is \(D(P)\) whenever required by Lemma~\ref{lem:detect}. Every unused field in the infinite family fails \(Q(A,J)\), since distinct fields of degree \(h\) cannot embed into one another. All these fields satisfy \(P\).

Joins are preserved directly. In a meet, the cross terms \(p_i\wedge p_j\) for \(i\ne j\) and \(p_i\wedge Z(A)\) are absorbed by \(B_0\) in \eqref{eq:common}. The surviving terms give \(Q(A\cap A',J\cap J')\). The two coordinates are distinguished by the tests
\begin{equation}\label{eq:read}
             Q(A,J)(F_i)=1\iff i\in J,\qquad
             Q(A,J)(K_{D_I})=1\iff I\in A .
\end{equation}
Indeed \(\pt F(F_i)=0\), and no \(F_i\) embeds into \(K_{D_I}\) by the constant field assertion. The second equivalence now follows from Lemma~\ref{lem:coordinates}. This proves injectivity.

For the upper bound in \eqref{eq:dimension}, each \(Z_D\) has a presentation of dimension \(|D|\), the \(p_i\) have dimension zero, and \(d(R)\le c+1\). For the lower bound fix \(I\in\min A\). A point of any presentation \(Y\) of \(Q(A,J)\) over \(K_{D_I}\) descends to a residue subfield \(M\subseteq K_{D_I}\) with \(\trdeg_k M\le\dim Y\). All terms except \(Z(A)\) fail over \(K_{D_I}\), hence also over \(M\). Some \(Z_{D_{I'}}\) with \(I'\in\min A\) is true over \(M\). Extending to \(K_{D_I}\) forces \(I'\subseteq I\), whence \(I'=I\). In particular \(M\) contains a copy of \(F\), which must equal the constant field \(F\) by degree. By Lemma~\ref{lem:coordinates}, \(M\) contains all the coordinate fields \(F(C_j)\) for \(j\in D_I\). Their compositum is \(K_{D_I}\), of transcendence degree \(|D_I|=c+1+|I|\). Maximizing over \(I\in\min A\) proves the lower bound.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Embed \(B\) into a finite powerset by sending each element to the nonzero join-irreducibles below it. Distributivity makes these elements join-prime, and finite descent expresses every element as a join of them. This preserves binary meets and joins. For a one-element lattice use just the empty subset of a one-element set. For \(n\ge c+1\) use the principal upper set in \(\mathcal U\) generated by \(I_n=\{i\in\N:i\le n-c-1\}\). In particular \(I_{c+1}=\varnothing\). These upper sets form a strictly descending chain. Restrict Proposition~\ref{prop:lattice} to its product with the copy of \(B\). Equations~\eqref{eq:dimension} and~\eqref{eq:read} give \eqref{eq:grid}. The fields unused in the construction certify all strict inequalities with \(P\) simultaneously.
\end{proof}

\begin{cor}\label{cor:range}
Under the hypotheses of Theorem~\ref{thm:main}, a nonsingleton fiber has no minimal element. Its dimensions are exactly the integers \(n\ge d_{\min}\), where \(d_{\min}\) is \(c\) or \(c+1\).
\end{cor}
\begin{proof}
Theorems~\ref{thm:local} and~\ref{thm:mixed} give the alternatives for \(d_{\min}\). Theorem~\ref{thm:main} gives all \(n\ge c+1\) strictly below each solution.
\end{proof}

For instance, take \(H=1\) with no tests and no prescribed spectrum. There exists a three-dimensional solution \(P\) by Theorem~\ref{thm:main}. Apply the theorem again below \(P\). Since \(c=0\), there are strict solutions of dimensions one and four with the same spectrum as \(P\). Thus taking a strictly smaller predicate can change dimension in either direction even with all degrees fixed.

\subsection{Sharpness and a boundary example}

\begin{prop}\label{prop:sharp}
For every number field \(k\) and every \(d\ge1\) there is a proper predicate \(H\) of dimension \(d\) such that the profile with hull \(H\), no field tests and \(S=D(H)\) has precisely one solution of dimension \(d\), namely \(H\). It has strict solutions of every dimension \(n\ge d+1\).
\end{prop}
\begin{proof}
Take \(d\) quaternion algebras over \(k\) ramified at disjoint pairs of finite places, each unramified elsewhere. Such algebras exist by the classification by local invariants \cite{Voight}. Their classes are independent by restriction to the indicated completions. Let \(W\) be the product of their Severi--Brauer conics and \(H=P_W\). Every rational self-map of \(W\) is dominant by Karpenko and Merkurjev \cite[Theorem~2.1 and Corollary~2.7]{KM}. Indeed at each step every class outside the span of the preceding classes is nonzero, hence has index at least two. The chosen class has index two, so this is a minimal basis in the sense of \cite[\S2]{KM}. The argument of Lemma~\ref{lem:factors} gives \(d(H)=d\).

For any solution of dimension \(d\), choose a smooth stratum with a point over \(k(W)((t))\). As in the proof of Theorem~\ref{thm:local}, the map from \(W\) to its compactification must be dominant. Some nonempty open of \(W\) thus maps to the stratum. Whenever \(H(K)=1\), all the conics split over \(K\), so \(W_K\) is a product of projective lines. Its \(K\)-points are dense since \(K\) is infinite. The open therefore supplies a point on the stratum, proving equality of the solution with \(H\). The last claim follows from Theorem~\ref{thm:main}.
\end{proof}

For \(d=0\) the profile with \(H=1\), no field tests and no spectrum has only one zero-dimensional solution and admits all positive dimensions. For sharpness at dimension zero with a prescribed spectrum, use two nonisomorphic quadratic factors, \(S=2\N\) and no field tests. The hull is the only zero-dimensional solution and Theorem~\ref{thm:main} gives all higher dimensions. Prescribing \(D(P)=\N\) for \(H=1\) forces \(P(k)=1\), hence uniqueness. Thus the positive-dimension hypothesis on \(P\) is necessary for the general assertion about retaining \(D(P)\) below \(P\).

\begin{example}[One transcendental positive test]\label{ex:trans}
The algebraicity hypothesis on the positive tests matters. For the conic \(W/\Q\) of Section~\ref{sec:closures}, take \(H=P_W\) and require \(P(\Q(W))=1\). A point at the generic field gives a morphism from a nonempty open of \(W\) to a presentation of \(P\). Over every field splitting \(W\), the conic is a projective line and that open has a point. Hence \(P=H\), although \(d(H)=1\) since \(\Q\) is algebraically closed in \(\Q(W)\) and \(W(\Q)=\varnothing\).
\end{example}

\Needspace{13\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}